\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Joint fluctuations of free and ground-state energies in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Edwards-Anderson model, free energy, ground states, central limit theorem, log-concave disorder, link overlap}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468673}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Joint fluctuations of free and ground-state\\energies in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
We prove a joint central limit theorem for total free and ground-state
energies in the zero-field Edwards--Anderson model. In two dimensions
any iid bond law with a finite second moment suffices, including random
signs. In every dimension $d\ge2$ we treat even log-concave densities.
After centering by the finite-volume means and dividing by the square
root of the volume, the limiting law is independent of deterministic
boundary rewards and exclusions. We give rates and prove positive
definiteness at distinct temperatures for common nonconstant disorder
with infinite support or with zero in its support. The main step is to
bound the variance of the change in energy when the boundary changes.
For jointly Gaussian bond fields in free cubes we also identify the covariance and
its null space. Rotating the bonds toward independent disorder gives a
Gaussian process limit. At zero temperature the limiting slope contains
an independent Gaussian term whose variance vanishes exactly when the
stationary conditional law of ground-state pairs concentrates on one pair.
\end{abstract}

\section{Fluctuations of the total energy}

For a square of side $L$, omitting the interactions across a straight cut
can change the free energy by order $L$. This is also the scale on which
we expect the energy to fluctuate from sample to sample. Even an
accurate estimate of the average cost of a cut leaves a question about
the fluctuations of that cost. We show that the variance of a boundary
comparison is small enough to replace one large system, after centering,
by independent smaller ones. This gives a joint Gaussian limit down to
zero temperature without assumptions on decay of spin correlations.

\subsection{Model and limits}

Let $\Lambda_L=\{1,\ldots,L\}^d$, $d\ge2$, with $V=L^d$ sites and
internal nearest-neighbor edges $E_L$. Write $\partial\Lambda_L$ for the
outermost vertex layer. For Ising spins $\sigma_x=\pm1$ put
$B_{xy}(\sigma)=\sigma_x\sigma_y$. A boundary score $h$ is any
deterministic function of the spins on $\partial\Lambda_L$ taking
values in $\R\cup\{-\infty\}$ and finite somewhere. Define
\[
 H(J,\sigma;h)=\sum_{e\in E_L}J_e B_e(\sigma)+h(\sigma_{\partial\Lambda_L}),
 \qquad
 F_{L,T}(J;h)=
 \begin{cases}
 T\log\sum_\sigma \exp(H(J,\sigma;h)/T),&T>0,\\
 \max_\sigma H(J,\sigma;h),&T=0 .
 \end{cases}
\]
These are the negatives of the physical free and ground-state energies.
Negating the whole energy vector preserves the conclusions. At $T>0$
a nonnegative boundary weight $w$ is encoded by $T\log w$ with
$\log 0=-\infty$. Free boundary means $h=0$. We also allow periodic
wrap edges with independent disorder, as specified below.

Fix $k\ge1$ and $0\le T_1,\ldots,T_k<\infty$. The vectors
$(J_e^1,\ldots,J_e^k)$ are independent across edges, with a fixed law
that may depend on the edge direction. Dependence within a vector is
arbitrary. Write $F_L^i=F_{L,T_i}(J^i;h_{L,i})$ and
\[
 X_L=V^{-1/2}(F_L-\E F_L),\qquad F_L=(F_L^1,\ldots,F_L^k).
\]
The expectation averages all disorder in the finite system. The rim
scores can vary freely with $L$ and $i$. Periodic wraps, when used,
carry independent vectors of the corresponding directional laws and
enter as additional interactions between rim spins.

Let $W_p$ be the infimum of the $L^p$ norm of Euclidean distance over
couplings, $d_K$ the supremum distance of distribution functions and
$d_{\rm TV}$ the supremum of probability differences in absolute value
over Borel sets. Write $\ell(L)=\log(2+\log L)$ and
$\eta_b=1/\log_2 b$ for $b>1$.

\begin{theorem}[Joint bulk fluctuations]\label{th:bulk}
Under the preceding conventions, suppose that one row of the following
table applies. In the last two rows each coordinate has the specified
common marginal law across edges.
\[
\begin{array}{lll}
\text{dimension}&\text{bond assumption}&r_L\\[2pt]
d=2 &\text{finite second moments}&\ell(L)^{-1/2}\\
d\ge2&\text{even log-concave densities}&(1+\log L)^{-\eta_{6d}/2}\\
d\ge2&\text{standard Gaussian marginals}&(1+\log L)^{-\eta_d/2}
\end{array}
\]
There is a positive semidefinite matrix $\Sigma$, independent of the
boundary choices, such that for $Z\sim N(0,\Sigma)$
\[
 W_2(X_L,Z)\longrightarrow0,\qquad
 \norm{\Cov X_L-\Sigma}_{\op}\le C r_L.
\]
If all coordinates have finite moments of order $2+\delta$ for some
$\delta>0$, then
\[
 W_2(X_L,Z)\le C r_L,\qquad
 d_K(u\cdot X_L,u\cdot Z)\le C_u r_L
 \quad\text{whenever }u^\top\Sigma u>0 .
\]
The convergence and bounds are uniform over the boundary choices.
\end{theorem}

For example, independent fair signs in the plane give the first rate
for all three errors. The theorem in dimensions $d\ge3$ imposes
distributional assumptions beyond a second moment. Positive variance
admits a more general argument.

\begin{theorem}[Lower bounds at distinct temperatures]\label{th:positive}
In every $d\ge2$, use the same iid bonds at all temperatures, including
any periodic wraps. Suppose their common real law $\mu$ is nonconstant
with finite second moment, and the $T_i$ are distinct. If $k=1$, or if
$0\in\supp\mu$ or $\supp\mu$ is infinite, then
\[
 \liminf_{L\to\infty}\ \inf_{\text{boundary choices}}
 \lambda_{\min}(\Cov X_L)>0 .
\]
\end{theorem}

Thus whenever both theorems apply the limiting covariance is positive
definite. For finite support avoiding zero, including signs of fixed
magnitude, the lower bound here concerns one temperature.

\subsection{Gaussian bonds and rotations}

For the next two theorems take free cubes without wraps. We first
specify the object which determines the covariance. For iid standard
Gaussian disorder $J$ on $\Z^d$ there is a unique stationary joint law
of $J$ and one spin sample at temperature $T$
\cite[Theorem~1]{gauge}. Stationarity is simultaneous translation
invariance. At $T>0$, given $J$ and all exterior spins, a finite
set has Gibbs weights for the interactions meeting it. At $T=0$ the
sample admits no finite spin change increasing the score. The
conditional law given $J$ is invariant under global spin flip. Write
$b_e^i(J)$ for its conditional mean of $B_e$ at $T_i$. In particular,
at zero temperature this law specifies a probability kernel on pairs
$\{\sigma,-\sigma\}$, potentially with more than one pair in its support.

Take two such Gaussian fields $J,\widetilde J$ with correlation $r$
on corresponding edges, jointly Gaussian and independent across edges.
For the edges $e_\ell$ from the origin in the positive coordinate
directions put
\begin{equation}\label{eq:q}
 q_{ij}(r)=\sum_{\ell=1}^d \E[b_{e_\ell}^i(J)b_{e_\ell}^j(\widetilde J)],
 \qquad K_{ij}(s)=\int_0^s q_{ij}(r)\,dr,\qquad -1\le s\le1 .
\end{equation}
The sum uses edges per site, so the maximal possible self-overlap is $d$.

\begin{theorem}[Correlated Gaussian fields]\label{th:noise}
For fixed $d\ge2$, $k$ and temperatures as above, let the edge vectors
be independent $N(0,R)$ with any correlation matrix $R$. Set
$\Delta_L=(\log L)^{-\eta_d}$ for $L\ge2$. Then
$\Sigma_{ij}=K_{ij}(R_{ij})$ defines a covariance matrix. For
$Z\sim N(0,\Sigma)$,
\begin{align*}
 \max_{i,j}|\Cov(X_L^i,X_L^j)-\Sigma_{ij}|
 +\sup_{\substack{h\in C^2(\R^k)\\ \sup_x\norm{D^2h(x)}_{\op}\le1}}
 |\E h(X_L)-\E h(Z)| &\le C\Delta_L ,\\
 W_1(X_L,Z)&\le C\sqrt{\Delta_L},\\
 \max_i d_{\rm TV}(X_L^i,Z_i)&\le C\Delta_L .
\end{align*}
These bounds are uniform even for singular $R$ varying with $L$.
For fixed $R$ one has $W_1(X_L,Z)\le C_R\Delta_L$. The null space
of $\Sigma$ is spanned by the coordinate differences
$\mathbf e_i-\mathbf e_j$ with $T_i=T_j$ and $|R_{ij}|=1$.
\end{theorem}

\begin{theorem}[Rotation and the ground-state slope]\label{th:rotation}
Fix $d\ge2$ and a single $T\in[0,\infty)$. For independent standard
Gaussian fields $J,J'$ write $X_L(\theta)$ for the centered normalized
free-boundary score at $J_\theta=J\cos\theta+J'\sin\theta$.
In the uniform topology of continuous $2\pi$-periodic functions,
$X_L$ converges in law to a centered Gaussian process $G$ with covariance
$K(\cos(\theta-\phi))$, suppressing the two identical indices
in~\eqref{eq:q}. At $T=0$ one has the joint convergence
\[
 (X_L,X_L'(0))\ \Longrightarrow\
 \big(G,G'(0)+\sqrt{d-q(1)}\,N\big),
\]
where $G'(0)$ is the mean-square derivative and $N$ is standard normal
independent of $G$. The extra variance vanishes exactly when the
stationary conditional law on ground-state pairs is a point mass for
almost every $J$.
\end{theorem}

The distinction between two slopes is substantive. A finite free cube
at zero temperature has almost surely deterministic bond products given
its disorder. In the infinite system a conditional bond mean can have
modulus less than one if the kernel gives weight to different pairs.
The theorem gives a criterion for concentration of that kernel. It
leaves its actual concentration undecided.

\subsection{Earlier results and the arguments}

Wehr and Aizenman \cite[Theorem~2.3, Lemma~4.1 and \S5.2]{WA} gave
volume-order variance bounds for extensive functions of random
couplings and raised the question of a normal limit for centered
finite-volume energies. Their disjoint block projections underlie
Theorem~\ref{th:positive}. Chatterjee
\cite[Theorems~1.1--1.2]{Chat} proved a central limit theorem down
to zero temperature for the ferromagnetic random-field Ising model
with plus or minus boundary under suitable field hypotheses. In
$d\le2$ his results allow arbitrary sequences of fixed boundary spins.
Here the random variables multiply spin products and both signs of
the interaction are allowed.

Section~\ref{sec:blocks} reduces Theorem~\ref{th:bulk} to a variance
estimate for two copies of the same cube with different boundary
scores. The centered error of replacing the cube by tiles has a
separate variance contribution for each tile. Conditioning on the
exterior converts this contribution into the boundary comparison.
In the plane, Section~\ref{sec:plane} obtains the estimate by a dyadic
martingale argument. Deleting three edges at an interior site lets us
control fourth moments of increments using only second moments of the
bonds. For log-concave disorder in arbitrary dimension,
Section~\ref{sec:log} uses a change to Gaussian quantile coordinates.
A local comparison of pinned samples then controls those terms of a
Hermite expansion that miss a range of distances. Section~\ref{sec:positive}
proves the lower bounds by identifying local perturbations with
linearly independent temperature responses.

For the scalar Gaussian limit in free cubes there is a short route once
the noisy link-overlap estimate of \cite[Theorem~1]{annulus} is
available. Chen, Dey and Panchenko
\cite[Theorem~2 and \S3, (29)--(32)]{CDP} used Gaussian interpolation,
overlap concentration and Stein's equation for the free energy of
mean-field mixed spin glasses with external field. Chen, Handschy and
Lerman \cite[Theorem~3]{CHL} gave the corresponding ground-state
fluctuation result for mixed even Ising models with positive field,
with superconcentration at zero field. The scalar variance integral
and total variation argument here adapt the former method directly.
For the lattice Hamiltonian, the covariance of two scores at prescribed
spin configurations involves the sum of products of their bond variables.
This explains the appearance of~\eqref{eq:q}. Section~\ref{sec:noise}
carries out the joint approximation and separates the temperatures
even for perfectly correlated disorder. Section~\ref{sec:rotation}
compares the derivative of the finite-volume score with that of the
limiting process.

\section{From a boundary comparison to independent cubes}\label{sec:blocks}

We prove the reduction first. Here and below $C,c>0$ may change between
lines. They can depend on the fixed dimension, list of temperatures,
number of coordinates and bond laws, and are independent of boundary
scores and box sizes.

\begin{proposition}[Block comparison]\label{pr:blocks}
Assume the setting of Theorem~\ref{th:bulk} with finite second moments
and replace its table of assumptions by the following condition.
For each coordinate, on a dyadic cube of side $R\ge2$ without wraps,
with common internal bonds at its specified temperature, suppose
\begin{equation}\label{eq:rim}
 R^{-d}\Var\big(F_{R,T}(J;h)-F_{R,T}(J;\widetilde h)\big)
 \le\epsilon(R),\qquad \epsilon(R)\longrightarrow0
\end{equation}
uniformly in the two deterministic scores. For any dyadic $R$ with
$2\le R\le L$ put
\[
 n=\lfloor L/R\rfloor^d,\qquad b=\epsilon(R)+R^{-1}+R/L.
\]
Then $X_L$ converges in $W_2$ to a common $Z\sim N(0,\Sigma)$,
with $\norm{\Cov X_L-\Sigma}_{\op}\le C\sqrt b$.
With finite moments of order $p=2+q$, $0<q\le1$, put $\rho=q^2/(8p)$.
Then
\begin{align*}
 W_2(X_L,Z)&\le C(\sqrt b+n^{-\rho}),\\
 d_K(u\cdot X_L,u\cdot Z)&\le C_u(\sqrt b+n^{-2\rho/3})
 \quad\text{if }u^\top\Sigma u>0.
\end{align*}
One can include $O(L^{d-1})$ extra independent edge vectors with
uniformly bounded second moments, independent of the interior and
coupling pairs of rim spins, including periodic wraps.
\end{proposition}

\begin{proof}
Tile from one corner by $n$ disjoint cubes of side $R$, leaving strips
of width less than $R$. Let $S$ be the sum of their free score vectors,
each centered, divided by $\sqrt V$, on the same disorder as $X_L$.
Set $D=X_L-S$.

\paragraph{A variance estimate for the error.}
Group all edge vectors internal to a given tile together, with every
remaining edge vector a separate group. These groups are independent.
Write $\E_i$ for integration over group $i$ alone. For any square
integrable function $Y$ of all groups with values in $\R^k$,
\[
 \E|Y-\E Y|^2\le\sum_i\E|Y-\E_iY|^2.
\]
Indeed the Doob increment in revealing group $i$ is the conditional
expectation of $Y-\E_iY$ given the groups through $i$. Use orthogonality
of the increments and contraction in $L^2$. Each scalar score changes by
at most the absolute change in a single bond, by comparing every allowed
spin configuration. Applying the inequality with single-edge groups,
or resampling one edge at a time in its right side, bounds both
$\E|X_L|^2$ and $\E|S|^2$ by a constant.

Now freeze every group except one tile interior. For prescribed tile
spins, summing the exterior Gibbs weights leaves a nonnegative factor
depending on the tile only through its rim. Indeed all interactions
crossing the tile boundary meet the rim, and every tile vertex in the
outermost layer of $\Lambda_L$ is on the tile rim. The factor is
positive for at least one pattern since the full box has allowed
states. At zero temperature maximizing over the exterior gives a
boundary score in the same manner. This argument includes the frozen
extra edges. Thus the variable part of each coordinate of $\sqrt V D$
is a difference as in~\eqref{eq:rim}, with the second boundary free.
The tile contributes at most $kR^d\epsilon(R)/V$ to the variance bound.
There are $O_d(V/R)$ seam edges and $O_d(VR/L)$ edges incident to the
uncovered strips. Each remaining edge, including any extra edge, costs
$O(1/V)$ by the single-bond estimate. Hence
\begin{equation}\label{eq:compare}
 \E|D|^2\le\sum_i\E|D-\E_iD|^2\le Cb.
\end{equation}

\paragraph{A common limiting covariance.}
For a centered $Y$ write $N_Y$ for the centered Gaussian law matching
its covariance. A joint Gaussian with the covariance of $(X_L,S)$
couples $N_{X_L}$ and $N_S$ with mean squared error $\E|D|^2$.
The law $N_S$ is the dilation by $\sqrt\alpha$ of $N_{X_R^{\rm free}}$,
where $\alpha=nR^d/V$ and $1-\alpha\le dR/L$. In particular
\begin{equation}\label{eq:cauchy}
 W_2(N_{X_L},N_{X_R^{\rm free}})\le C\sqrt b.
\end{equation}
Compare two large sizes through the same fixed $R$, then send $R$ to
infinity. By Cauchy--Schwarz the difference of covariance matrices
in operator norm is bounded by $C$ times the $W_2$ distance under
our second moment bounds. Thus they are uniformly Cauchy and have a
common limit $\Sigma$. Continuity of the positive semidefinite square
root, applied to a common standard Gaussian vector, gives
$N_{X_L}\to N(0,\Sigma)$ in $W_2$. Letting $L\to\infty$ for fixed $R$
in~\eqref{eq:cauchy} bounds the distance from $N_{X_R^{\rm free}}$
to the limit by $C\sqrt{\epsilon(R)+R^{-1}}$. The triangle inequality
now gives
\[
 W_2(N_{X_L},Z)+W_2(N_S,Z)\le C\sqrt b
\]
and proves the asserted covariance rate.

\paragraph{The independent sum.}
We have $S=\sqrt{\alpha/n}\sum_{i=1}^n Y_i$ with iid copies $Y_i$ of
$X_R^{\rm free}$. At fixed $R$ the multivariate central limit theorem
gives $W_2(S,N_S)\to0$ since the second moments converge as well.
Together with~\eqref{eq:compare} and the Gaussian comparison this
proves the qualitative assertion, first sending $L\to\infty$, then
$R\to\infty$.

For the rate we need $\sup_R\E|Y_i|^p<\infty$. A scalar Doob increment
of the unnormalized score when revealing edge $e$ is bounded by
$|J_e|+\E|J_e|$ by resampling. In particular the conditional second
and $p$th moments are bounded. For a partial sum $x$ and the next
increment $y$, Taylor expansion gives
\[
 |x+y|^p\le |x|^p+p|x|^{p-2}xy+
 C_p\big(|x|^{p-2}y^2+|y|^p\big).
\]
The linear term averages to zero and after $m$ increments
$\E|x|^{p-2}\le C m^{(p-2)/2}$ by orthogonality. Summation and division
by $(R^d)^{p/2}$ give the moment bound, coordinate by coordinate.
The same argument bounds the $p$th moment of $S$.

Smooth the laws of $S$ and $N_S$ by convolution with $N(0,h^2 I_k)$.
Their resulting total variation distance is at most
$C h^{-p} n^{-q/2}$. Indeed a test bounded by one after convolution
has derivatives of orders $j=2,3$ bounded by $C h^{-j}$, by differentiating
the density. The error after the quadratic term at displacement $z$
is at most
\[
 C\min\{|z/h|^2,|z/h|^3\}\le C|z/h|^p.
\]
Replace one summand at a time by an independent Gaussian of matching
covariance. The terms through second order cancel after conditioning
on all other summands. Summing the remainder bounds proves the claim.
Couple the two smoothed densities on their common minimum. For $h\le1$
the $p$th moments remain bounded, so H\"older's inequality on the
unmatched event and removal of the smoothing give
\[
 W_2(S,N_S)\le C\big[h+(h^{-p} n^{-q/2})^{q/(2p)}\big].
\]
Take $h=n^{-q/(4p)}$ and use~\eqref{eq:compare} to obtain the $W_2$ rate.

\paragraph{Crossing a fixed level.}
A direct application of Chebyshev's inequality to $D$ would lose part
of the boundary rate for distribution functions. We use the sum of
conditional variances in~\eqref{eq:compare} as well. Normalize
$u\cdot S$ to variance one, writing it as $T_*=\sum_{i=1}^n\xi_i$,
with $\xi_i$ the independent centered tile terms. Scale $u\cdot D$
by the same factor and denote the result by $B$. The factor is
bounded for large $R$ because $\alpha\ge2^{-d}$ and the limiting
projected variance is positive. Bounded $R$ is covered by increasing
the constant since $b\ge1/R$.

Fix a threshold $z$, choose $a=A/\sqrt n$ and put
\[
 H(t,r)=\max(-r-a,\min(t-z,r+a)).
\]
In the sum for $\E[T_* H(T_*,|B|)]$ subtract
$H(T_*-\xi_i,|\E_i B|)$ against each $\xi_i$. This has expectation
zero by independence. Replacing $|\E_i B|$ by $|B|$ in the subtracted
term costs at most
\[
 \sum_{i=1}^n\E\big[|\xi_i|\,|B-\E_iB|\big]
 \le \Big(\sum_{i=1}^n\E|B-\E_iB|^2\Big)^{1/2}
 \le C_u\sqrt b .
\]
For the remaining terms monotonicity gives
$\xi_i(H(T_*,|B|)-H(T_*-\xi_i,|B|))\ge0$. Equality to $\xi_i^2$
holds when $|T_*-z|\le|B|$ and $|\xi_i|\le a$, because the segment
stays in the linear part. Using $|H(T_*,|B|)|\le |B|+a$ gives
\[
 \E\left[\ind_{\{|T_*-z|\le |B|\}}\sum_i
        \xi_i^2\ind_{\{|\xi_i|\le a\}}\right]
 \le \norm{B}_2+a+C_u\sqrt b .
\]
The truncated sum has mean at least $1-C_u A^{-q}$ by the uniform
$p$th moment bound, and variance at most $a^2\sum_i\E\xi_i^2=a^2$.
Take $A$ fixed with the mean at least $1/2$ and replace the sum in
the display by its mean at cost at most $a$. Thus the probability
of a crossing is $O_u(\sqrt b+n^{-1/2})$. The distance from $T_*$
to a standard normal in $d_K$ is $O_u(n^{-2\rho/3})$ by the independent
sum $W_2$ bound, using Chebyshev's inequality at distance $n^{-2\rho/3}$
and the bounded normal density. Undo the scaling. The two projected
Gaussian standard deviations differ by $O_u(\sqrt b)$ and are bounded
away from zero. The distribution functions therefore differ by that
order, by differentiating the Gaussian distribution function in its
scale. This proves the scalar bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bulk} given the boundary estimates]
For the first two rows, Propositions~\ref{pr:plane} and~\ref{pr:log}
below give $\epsilon(R)\le C r_R^2$. For standard Gaussian marginals
use \cite[Corollary~6]{annulus}, which gives
$C_d(\log R)^{-\eta_d}$ uniformly in the boundary weights and positive
temperature. To include any zero-temperature bonuses, apply the
positive-temperature bound with weights $\exp(h/T)$ and take
$T\downarrow0$ at fixed $R$. The error between each scaled log sum
and its maximum lies in $[0,TR^d\log 2]$. Thus the same variance bound
holds for these maxima. Take a dyadic $R$ comparable to $\sqrt L$
in Proposition~\ref{pr:blocks}. All terms decaying as a positive
power of $L^{-1}$ are absorbed into $C r_L$.
\end{proof}

The centering and independence assumptions matter. A deterministic
constant of arbitrary size added to the boundary changes the mean.
Allowing a random boundary score could even add an independent
fluctuation of order $\sqrt V$. A single coin shared across edges to
choose between identical and independent copies of a nondegenerate
field would mix two Gaussian limits of different covariances.

\section{Boundary variance with a second moment in the plane}\label{sec:plane}

We allow outgoing interactions here to make the local cancellation
explicit. Orient the lattice edges to the north and east. A bond is
assigned to its initial vertex.

\begin{proposition}\label{pr:plane}
On $Q=\{1,\ldots,R\}^2$ let $E$ be the internal edges, $B=\partial Q$
and $D$ any subset of the oriented bonds leaving $Q$ with tail in $Q$.
Suppose the bonds on $E\cup D$ are independent and $\E J_e^2\le s^2$.
For $j=1,2$ take a finite auxiliary space $\Omega_j$ and scores on
$(\sigma,\tau)\in\{\pm1\}^Q\times\Omega_j$ of the form
\[
 H_j=\sum_{e\in E}J_e B_e(\sigma)+A_j(\sigma_B,\tau)
       +\sum_{e\in D}J_e h_{j,e}(\sigma_B,\tau).
\]
Here $A_j$ is deterministic, finite somewhere with values in
$\R\cup\{-\infty\}$, and the deterministic $h_{j,e}$ satisfy
$|h_{j,e}|\le1$. At a common $T\ge0$ take the scaled log sums $F_j$
over both variables, using maxima at zero. Then
\[
 \Var(F_1-F_2)\le C s^2 R^2/\ell(R)
\]
with a numerical constant uniform in all these choices.
\end{proposition}

\begin{proof}
We adapt the comparison of the two halves of a dyadic square in
\cite[Proposition~3]{perimeter}. The exponential moment condition
there need not hold. We retain a truncated part of the conditional
variance and use a tilt growing only linearly on its upper tail.

We can assume $s>0$ and put $W=(F_1-F_2)/s$. Changing a set of
couplings costs at most twice the sum of absolute changes divided
by $s$ in $W$. Pad $Q$ to a dyadic square of side $N$ with
$R\le N<2R$, anchored at the same corner. Recursively visit the four
children of each square in fixed order. At site $i$ reveal its group
of at most two assigned bonds, empty outside $Q$. Each dyadic square
in the tree is consecutive in this order. Write $\mathcal F_i$ for the
resulting filtration and $d_i$ for the increments of
$\E[W\mid\mathcal F_i]$. For $W^{(i)}$ obtained by independently
resampling this group,
\[
 d_i=\E[W-W^{(i)}\mid\mathcal F_i],\qquad
 \E[d_i^2\mid\mathcal F_{i-1}]\le C_0 .
\]
The latter follows by conditional Jensen since the bound on the change
depends only on the group and its independent copy. Take $C_0\ge1$.

\paragraph{A fourth moment away from the rim.}
For an edge $e$ with strict interior tail $x$, delete the other three
edges incident to $x$ in both systems. Summing over $\sigma_x$
contributes the same $T\log(2\cosh(J_e/T))$ to each, or $|J_e|$ in
the maximum. This holds for every configuration of the remaining
variables since the exclusions do not touch $x$. The modified difference
is independent of $J_e$. Comparing before and after resampling just
this edge yields
\[
 |W-W^{(e)}|\le
 \min\left\{2|J_e-J_e'|/s,\quad
             4\sum_{f\ni x,\,f\ne e}|J_f|/s\right\}.
\]
The two entries are independent with bounded second moments, so the
minimum has bounded fourth moment by $\min(a,b)^4\le a^2b^2$ for
$a,b\ge0$. Resample a group one edge at a time. Each intermediate
array still has the original product law, and Jensen's inequality now
gives $\E d_i^4\le C$ off the rim. We need this only unconditionally.

\paragraph{A tail bound at each scale.}
For a square in the tree of side $m$, let $P$ be its intersection
with $Q$. Delete all internal edges of $Q$ with exactly one endpoint
in $P$, in either orientation, all edges within $P$ incident to $B$,
and all outgoing edges of $D$ assigned to $P$. At most $Cm$ edges
are involved because $P$ is a rectangle with sides at most $m$
and $|P\cap B|\le4m$. The part on $P\setminus B$ now separates,
contributing equally to both systems. The modified difference uses
no inputs assigned to the block, so its conditional means just before
and after that block agree.

The change in $W$ is bounded by
$S=2\sum_{e\text{ deleted}} |J_e|/s$ with $\E S\le Cm$ and
$\Var S\le Cm$ by independence. The absolute block increment is
therefore at most the sum of the conditional means of $S$ just before
and after the block. Both conditional means have variance at most
$Cm$. For a sufficiently large numerical $b$ this implies
\begin{equation}\label{eq:tail}
 \Prob\left(\left|\sum_{i\text{ in block}}d_i\right|>bm\right)
 \le C/m .
\end{equation}

\paragraph{Variance across levels.}
Use one cutoff $H=N^{1/4}$ for the entire tree. Set
\[
 q_i=\E[d_i^2\ind_{\{|d_i|\le H\}}\mid\mathcal F_{i-1}],
 \qquad v=N^{-2}\sum_i\E q_i .
\]
Orthogonality, the fourth moments and the second moment bound on
the $O(N)$ rim groups give
\begin{equation}\label{eq:loss}
 0\le N^{-2}\Var W-v\le C(H^{-2}+N^{-1}).
\end{equation}
For each dyadic $m\ge2$ choose a uniform $m$-square independently of
the bonds and reveal the choice initially. Let $A,D_*$ be the averages
of $q_i$ on its first and second halves in exposure order. Each half
consists of two children. With expectation including the choice,
\begin{equation}\label{eq:energy}
 \E[(A+D_*)/2]=v,\qquad
 \sum_m\delta_m\le4C_0^2,\qquad
 \delta_m=\E(A-D_*)^2.
\end{equation}
Indeed for a fixed array the spatial mean square of the block averages
increases by the spatial average of $(A-D_*)^2/4$ on splitting into
halves. Splitting into children only increases it further. Telescope to
the leaves and use $0\le q_i\le C_0$.

Assume $v\ge1/\ell(N)$ and $N$ large. We show that
$\delta_m\ge c\exp(-C/v)$ for every dyadic $m\ge\sqrt N$. This is
immediate if $\delta_m\ge v^2/4$. Otherwise~\eqref{eq:energy} gives
$\E A\ge3v/4$ and $U=\{A\ge v/2\}$ is known at the midpoint, with
$\Prob(U)\ge v/(4C_0)$. The second half cannot often have both a small
increment and substantial conditional variance under a suitable
change of measure.

\paragraph{Tilting the second half.}
Take $\lambda=K/v$ and $u=\lambda/m$ with $K$ a large fixed constant.
Uniformly on these levels $uH\le K\ell(N)N^{-1/4}\le1$ for large $N$.
Put $g(x)=e^x$ for $x\le1$ and $g(x)=1+x$ otherwise. Taylor's formula
and the tangent bound for the exponential give
\[
 1+x+cx^2\ind_{\{|x|\le1\}}\le g(x)\le e^x,\qquad
 g(x)^2\le1+2x+Cx^2.
\]
Over the second half alone define
\[
 Z=m^{-1}\sum_i d_i,\qquad
 M=\prod_i\frac{g(ud_i)}{\E[g(ud_i)\mid\mathcal F_{i-1}]}.
\]
By conditional centering each denominator is at least $1+cu^2q_i$,
so its logarithm is at least $c'u^2q_i$ since $u^2 C_0=o(1)$.
Each ratio has conditional mean one and conditional second moment
at most $1+Cu^2 C_0$. There are $m^2/2$ factors. Iteration and the
upper bound on $g$ give
\[
 \E[M\ind_U]=\Prob(U),\qquad
 \log M\le\lambda Z-c\lambda^2 D_*,\qquad \E M^2\le e^{C\lambda^2}.
\]
For $G=\{|Z|\le b\}$ use~\eqref{eq:tail} on the last two children,
obtaining $\Prob(G^c)\le C/m$. Hence
\[
 \E[M\ind_{G^c}]\le C e^{C K^2\ell(N)^2}N^{-1/4}\le\Prob(U)/4
\]
for large $N$ after fixing $K$. On $G\cap\{D_*\ge v/4\}$,
$\log M\le(Kb-cK^2/4)/v\le-\log4$ by a choice of $K$ using
$v\le C_0$. Elsewhere on $G$ we have $M\le e^{\lambda b}$. Splitting
$\E[M\ind_U]$ over these events yields
\[
 \Prob(U,D_*<v/4)\ge\tfrac12e^{-\lambda b}\Prob(U).
\]
On this event $(A-D_*)^2\ge v^2/16$, so
$\delta_m\ge c v^3e^{-Kb/v}\ge c'e^{-C/v}$ as required.
At least $(\log_2 N)/2$ levels qualify. Equation~\eqref{eq:energy}
gives $\log N\le C e^{C/v}$, hence $v\le C/\ell(N)$. This also
covers the case $v<1/\ell(N)$ and bounded sizes after increasing $C$.
Apply~\eqref{eq:loss}, use $R\le N<2R$ and rescale.
\end{proof}

\section{Even log-concave disorder in arbitrary dimension}\label{sec:log}

\begin{proposition}\label{pr:log}
Let $d\ge2$ and take iid bonds with an even log-concave probability
density $p$ on $\R$. In $\Lambda_L$ without wraps, use the same
disorder at a common $T\ge0$ with any two deterministic boundary
scores. Then
\[
 \Var(F_{L,T}(J;h_1)-F_{L,T}(J;h_2))
 \le C_{p,d} V(1+\log L)^{-\eta_{6d}} .
\]
The constant is independent of the scores and temperature.
\end{proposition}

We adapt the pinned gauge argument of \cite[\S\S3--4]{gauge} and the
marked Hermite argument of \cite[Lemma~2 and Theorem~3]{annulus}.
Gaussian coordinates make the degree of a polynomial useful as a
measure of the number of bonds it can involve. To use those coordinates
for $p$, we must carry the derivative of the quantile map through the
local comparison. We prove all estimates for $T>0$, writing
$\beta=1/T$. The fixed-volume bound $TV\log 2$ for the error in a
maximum then gives the endpoint. Constants in this section depend
only on $p,d$.

\subsection{Concentration with arbitrary exterior pins}

Let $P$ be a cube of side $R$ strictly inside $\Lambda_L$, and let
$B$ contain exactly the edges meeting $P$, including all crossing
edges. With fixed neighboring exterior spins $\tau$ write $\mu_J^\tau$
for the Gibbs measure on $P$ with these pins, and put $K_f=J_f B_f(\sigma)$
on $B$ using the extension by $\tau$.

\begin{lemma}\label{lem:pin}
For any bounded Euclidean $D$-Lipschitz function $H$ of the internal
$K_f$ there is a number $h$ independent of the pins such that
\begin{equation}\label{eq:pin}
 \E_{J_B}\max_\tau\mu_J^\tau |H(K)-h|
 \le C D R^{d/2-1/4}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\varepsilon=R^{-1/2}$ and tilt the bond density to
$p_\varepsilon(x)\propto p(x)\exp(-\varepsilon x^2/2)$. Denote the
tilted product law on $B$ by $Q$. Draw these bonds and then the pinned
sample. Changing variables on \emph{all} of $B$ to $K$ gives density
\[
 a(K)=2^{|P|}\frac{\exp(\beta\sum_{f\in B}K_f)}{Z_P^+(K)}
             \prod_{f\in B}p_\varepsilon(K_f),
\]
where $Z_P^+$ has all pins plus. Indeed for each sample the sign changes
preserve the product density. Multiplying the summation spins by the
sample and the pins by themselves converts the denominator to $Z_P^+$.
Each sample thus contributes the same expression. The density is
independent of $\tau$, and $a(K)e^{\varepsilon |K|^2/2}$ is log-concave
by convexity of $\log Z_P^+$.

Take $h=\int H a$. The Pr\'ekopa--Leindler argument for strong
log-concavity, as in \cite[Lemma~3]{gauge}, gives
\[
 \log\int e^{t(H-h)}a\le t^2D^2/(2\varepsilon).
\]
For completeness put $z=rx+(1-r)y$ with $0<r<1$. Strong
log-concavity and $H(x)-H(z)\le D(1-r)|x-y|$ give, for $t\ge0$,
\[
 (a(x)e^{tH(x)})^r a(y)^{1-r}
 \le a(z)\exp\{rtH(z)+r(1-r)t^2D^2/(2\varepsilon)\}
\]
by completing the square. Apply the integral inequality, take logarithms,
divide by $r$ and let $r\downarrow0$. Apply the same argument to
$-H$ for the other sign. This works also for bounded support.

For $Y=\max_\tau\mu_J^\tau |H-h|$, Jensen's inequality and summation
over both signs and all $2^{O_d(R^{d-1})}$ pin choices give
\[
 \log\E_Q e^{tY}\le CR^{d-1}+t^2D^2/(2\varepsilon),\qquad t>0.
\]
Write $P_0$ for the original product law on $B$. Its relative entropy
with respect to $Q$ satisfies
\begin{align*}
 \mathrm{Ent}(P_0\mid Q)
 &= |B|\left(\varepsilon\E J_e^2/2+
       \log\E e^{-\varepsilon J_e^2/2}\right)\\
 &\le |B|\varepsilon^2\E J_e^4/8 \le CR^{d-1}.
\end{align*}
Here use $e^{-x}\le1-x+x^2/2$ for $x\ge0$ and $\log z\le z-1$.
The fourth moment exists since in the unbounded case a decreasing
secant of $\log p$ on the positive half-line bounds the tail by an
exponential. Jensen's inequality with the density ratio gives
$t\E_{P_0}Y\le\mathrm{Ent}(P_0\mid Q)+\log\E_Q e^{tY}$.
Optimization proves~\eqref{eq:pin}.
\end{proof}

\subsection{Quantiles and a missing range of distances}

\begin{proof}[Proof of Proposition~\ref{pr:log}]
Let $G_e$ be independent standard Gaussians and write
$J_e=\psi(G_e)$ with $\psi=F_p^{-1}\circ\Phi$ the odd quantile map,
$F_p$ the distribution function of $p$ and $\Phi,\phi$ the Gaussian
distribution function and density. Put $b=\psi'=\phi/(p\circ\psi)$.
We first obtain
\begin{equation}\label{eq:quant}
 b(z)\le C(1+|z|),\qquad |b'(z)|\le C(1+|z|)^2\quad\text{a.e.}
\end{equation}
On the positive interior of the support,
$\bar F_p(x)/p(x)=\int_0^\infty p(x+y)/p(x)\,dy$ is nonincreasing
by log-concavity, where $\bar F_p=1-F_p$. For $z\ge0$,
$\phi(z)/(1-\Phi(z))\le C(1+z)$ by integrating the Gaussian density on
$[z,z+(1+z)^{-1}]$. Multiplying these estimates at $x=\psi(z)$
gives the first bound. At points of differentiability, integration of
the exponential of the tangent line gives
$0\le-(\log p)'(x)\le p(x)/\bar F_p(x)$. Hence
$b'=-zb-b^2(\log p)'(\psi)$ gives the second bound by the same Gaussian
estimate and symmetry. On the support interior $\log p$ is locally
Lipschitz and $\psi$ is locally bi-Lipschitz as a map onto this interior.
In particular $b$ is locally Lipschitz and even.

Write $F=F_{L,T}(J;h_1)-F_{L,T}(J;h_2)$ and let $m_e^i$ be the
respective Gibbs means of $B_e$. The derivatives
\[
 u_e=\partial_{G_e}F=b(G_e)(m_e^1-m_e^2)
\]
have $\norm{u_e}_2\le C$. For the product orthonormal Hermite
polynomials write hats for coefficients and $\delta_e$ for a unit
multi-index. Gaussian integration by parts gives
\begin{equation}\label{eq:grad}
 \widehat u_e(\alpha-\delta_e)=\sqrt{\alpha_e}\,\widehat F(\alpha)
 \qquad(\alpha_e>0).
\end{equation}
The growth bounds in~\eqref{eq:quant} and the coordinate Lipschitz
bound in $J$ justify integration. Thus a term of $F$ can be tested
through any edge in its support.

Orient edges positively and use sup distance between their initial
vertices. For $s\ge1$ put $A_e=A_e(s)=\{f:\dist(e,f)\le s\}$. For
$8(s+2)\le R\le L/4$ tile the interior excluding the outermost
layer with disjoint full cubes of side $R$. Retain edges $e$ with
$A_e$ internal to their tile. The uncovered strips and tile rims
discard at most $CV(R/L+s/R)$ edges.

Fix a tile $P$ and the Gaussian variables outside its incident edge set
$B$. Put
\[
 g_e=\E[u_e\mid G_{A_e},G_{B^c}],\qquad
 w_e(z)=\E_Z g_e(\lambda z+\sqrt{1-\lambda^2}\,Z),
 \qquad\lambda=e^{-1/q}
\]
for each retained edge, where $q\ge1$, $z$ ranges over the coordinates
on $A_e$ and $Z$ is standard Gaussian there. By~\eqref{eq:quant},
\begin{equation}\label{eq:smooth}
 |g_e(z)|+|w_e(z)|\le C(1+|z_e|),\qquad
 \norm{\nabla w_e(z)}\le C\sqrt q(1+|z_e|).
\end{equation}
Indeed differentiation of the Gaussian kernel in a unit direction $v$
inserts $\lambda(v\cdot Z)/\sqrt{1-\lambda^2}$, and Cauchy--Schwarz
gives the bound independently of the number of coordinates.

To apply Lemma~\ref{lem:pin} in the original bond variables put
$M^2=(\log R)/3$, clip $\psi^{-1}(J_{A_e})$ coordinatewise to
$[-M,M]$ and call the result $z$. Use the test
\[
 W_e(J_{A_e})=b(z_e)w_e(z).
\]
The clipped inverse extends constantly at the support ends and has
Lipschitz constant at most $Ce^{M^2/2}$ since $p\le p(0)$. By
\eqref{eq:quant} and~\eqref{eq:smooth}, $W_e$ is bounded and has
Lipschitz constant at most $C\sqrt q(1+M)^3e^{M^2/2}$.

To see how this test acts on the spin variables, change the signs of
any spins in $P$, multiplying incident bonds by the corresponding
endpoint signs. Both boundary scores are preserved. In Gaussian
coordinates the same changes of signs apply, since $\psi$ is odd.
The bond means at $e$ acquire the edge sign, and so does $u_e$ by
evenness of $b$. Averaging over $G_{B\setminus A_e}$ preserves this
transformation law by symmetry, as do Gaussian smoothing, odd clipping
and the even factor $b$. Taking the vertex signs to be the sampled
spins in $P$ gives
\[
 W_e(J_{A_e})B_e(\sigma)=W_e(K_{A_e}).
\]
Here $A_e$ is entirely internal, so the exterior spins do not enter
this equality.

Use~\eqref{eq:pin} for $H(K)=\sum_e W_e(K_{A_e})$ over retained tile
edges. Each edge belongs to at most $Cs^d$ neighborhoods, so by
Cauchy--Schwarz the Lipschitz constant of the sum is bounded by the
individual bound times $C R^{d/2}s^{d/2}$. Given exterior spins at
fixed disorder, both systems use the pinned law. Their exterior spin
distributions may differ, but each averaged test is within
$\max_\tau\mu_J^\tau|H-h|$ of the same $h$. Subtract, average over
$G_B$, and divide by $R^d$ to get
\[
 \left|R^{-d}\sum_e\E_{G_B} W_e(J_{A_e})(m_e^1-m_e^2)\right|
 \le C\sqrt q(1+M)^3s^{d/2}R^{-1/12}.
\]
We used $e^{M^2/2}=R^{1/6}$. Removing the clipping costs at most
$C(1+M+s^d)R^{-1/6}$ per edge. Indeed the absolute error is bounded
by $C(1+|G_e|)^2$ on the event some coordinate of $A_e$ exceeds $M$
in modulus and vanishes elsewhere. Integrate the Gaussian tail at $e$
and use independence and a union bound for the other coordinates.

Without clipping the expectation in each summand is
$\langle w_e,g_e\rangle$ on the Gaussian space of $A_e$. The factor
$b(G_e)$ in the test is essential here, converting the spin difference
into $u_e$. Gaussian smoothing multiplies Hermites of degree $l$ by
$\lambda^l$, as follows from the exponential generating function.
Consequently the inner product dominates
$e^{-1}\norm{\Pi_{\le q}g_e}_2^2$, where the projection restricts
degree on $A_e$ alone. For $R\ge s^{6d}$ the clipping error is
absorbed into the previous bound. Averaging over the exterior and
summing tiles yields
\begin{equation}\label{eq:projection}
 V^{-1}\sum_{e\ {\rm retained}}\norm{\Pi_{\le q}g_e}_2^2
 \le C\sqrt q(1+\log R)^2s^{d/2}R^{-1/12}.
\end{equation}
The norms now include the exterior. By product orthogonality this
projection of the conditional mean keeps every coefficient of $u_e$
with no indices in $B\setminus A_e$ and local degree at most $q$.
There is no restriction on the exterior degree.

\paragraph{Counting marks.}
View a multi-index $\alpha$ as $|\alpha|=\sum_e\alpha_e$ marks on
edges, allowing multiplicity. We arrange a short list of disjoint
distance ranges. A mark that sees another in a given range allows us
to split the remaining search in two disjoint regions. If it sees no
such mark, either there are already many nearby marks or the coefficient
is covered by~\eqref{eq:projection}.

Fix an integer $k_*\ge1$, put $a=\log_2(6d)$,
$n=\lceil\log_2(2k_*)\rceil$, and for $t\ge1$ set
\[
 s_1=2,\qquad
 R_j=\left\lceil e^{24t}2^{(48+24a)j}s_j^{6d}\right\rceil,\qquad
 s_{j+1}=16(R_j+2),\qquad 1\le j\le n .
\]
The recurrence gives $\log R_j\le C_d t(6d)^j$ by summing
$\sum_{i\ge1}i(6d)^{-i}$. Since $2^n\le4k_*$, taking
$t=c_d\log L/k_*^a$ with $c_d$ small ensures $R_n\le\sqrt L$ when
$t\ge1$. All the tile conditions then hold. At $s=s_j$, $R=R_j$
take $q=2^j$ in~\eqref{eq:projection}. Its right side, plus the
discarded cost $C(R_j/L+s_j/R_j)$, is at most $Ce^{-t}2^{-3j}$.
Indeed $(1+\log R_j)^2\le C_dt^2 2^{2aj}$ and
$s_j^{d/2} R_j^{-1/12}\le e^{-2t}2^{-(4+2a)j}$.
For the discarded cost use $R_j/L\le 1/R_j$.

For $1\le|\alpha|\le k_*$ let $b_j(\alpha)$ count marks having no
other mark at distance in $(s_j,R_j+2]$ and fewer than $2^j$ marks
within distance $s_j$, including themselves. We claim
\begin{equation}\label{eq:split}
 2^n\le|\alpha|+\sum_{j=1}^n 2^j b_j(\alpha).
\end{equation}
Start with any mark at level $n$, asking for weight $2^n$. At level
$j>0$, if a mark lies in the range, split the request into two of
weight $2^{j-1}$ centered at the current mark and that other mark.
Otherwise use $2^j$ actual nearby marks if available, and if there
are fewer, charge $2^j$ to the current counted mark. At level zero
use the mark itself. At a split the two centers are separated by
more than $s_j$, and each descendant stays within
$\sum_{i<j}(R_i+2)<s_j/2$ of its respective center, including any
terminal choice of nearby marks. Thus different branches use disjoint
regions. This proves~\eqref{eq:split} without double counting.

At a retained counted mark on $e$, all edges meeting its tile lie
within $R_j+2$ of $e$. The coefficient of $u_e$ in~\eqref{eq:grad}
therefore has zero indices in $B\setminus A_e$ and local degree at
most $2^j$. The squared coefficient supplies precisely the multiplicity
$\alpha_e$ times $\widehat F(\alpha)^2$. For a discarded $e$ use
$\norm{u_e}_2^2\le C$. This proves
\[
 V^{-1}\sum_{1\le|\alpha|\le k_*} b_j(\alpha)\widehat F(\alpha)^2
 \le C e^{-t}2^{-3j}.
\]
Since $|\alpha|\le 2^{n-1}$, the sum on the right in~\eqref{eq:split}
is at least $|\alpha|$. Multiply by $\widehat F(\alpha)^2$, sum,
and obtain
\[
 A(k_*)=V^{-1}\sum_{1\le|\alpha|\le k_*}
         |\alpha|\widehat F(\alpha)^2
 \le C\exp(-c_d\log L/k_*^a).
\]
For $t<1$ this follows on increasing $C$ from the total derivative
bound $V^{-1}\sum_e\norm{u_e}_2^2\le C$.

Finally Parseval's identity and $\sum_{k\ge m}1/(k(k+1))=1/m$ give
$\Var F/V=\sum_{k\ge1}A(k)/(k(k+1))$. For
$N=(1+\log L)^{1/a}$ the tail $k\ge N$ costs $O(1/N)$.
The terms with $N2^{-i-1}\le k<N2^{-i}$ cost at most
$C2^i e^{-c2^{ia}}/N$ for $L\ge2$. Summing proves the proposition,
including $T=0$ by the approximation stated above.
\end{proof}

\section{Positive variance and separation of temperatures}\label{sec:positive}

\begin{proof}[Proof of Theorem~\ref{th:positive}]
We use the block projection method of Wehr and Aizenman
\cite[Lemma~4.1 and its proof]{WA}. For joint positivity we need a
separation uniform over all unit vectors of coefficients. It is enough
to find this separation on a fixed finite cube.

Fix $u\in\R^k$ of norm one, put $Y=u\cdot F_L$, and take a cube $B$
of side $r$ disjoint from $\partial\Lambda_L$. Let $g_B(z)$ be the
expectation of $Y$ when the edges $E(B)$ internal to $B$ are set
to $z$ and every other coupling is integrated against its original law.
This version of the conditional mean is $\sqrt k$-Lipschitz in
$\ell^1$ by the single-edge bound. For disjoint cubes the centered
conditional means are orthogonal by independence. Each has inner
product with $Y-\E Y$ equal to its squared norm. Subtracting their
sum therefore gives
\begin{equation}\label{eq:orth}
 \Var Y\ge\sum_B\Var g_B(J_{E(B)}).
\end{equation}
Suppose that for some fixed $r,\delta>0$ there is a finite list of
pairs of configurations in $(\supp\mu)^{E(B)}$ such that for each
ambient box, block, set of boundary scores and $u$, at least one pair
has $g_B$ values separated by $\delta$. Balls of radius
$\delta/(4\sqrt k)$ in $\ell^1$ about the two configurations retain at
least half that gap. The minimum of their product-law probabilities
over this finite list is positive. Using independent copies to write
the variance as half the expected squared difference bounds every
block variance below by a common positive constant. For large $L$
one can pack at least $c_d L^d/r^d$ such cubes. In view of~\eqref{eq:orth}
it remains to construct the list.

\paragraph{One temperature.}
Cutting the edges crossing from $B$ to its complement changes the
conditional mean of $F_{L,T}$ by at most $2dr^{d-1}\E|J_e|$. The cut
score separates into a free cube and an exterior term independent of
$z$, also for maxima. We give two free-cube comparisons with gaps
of order $r^d$, then choose $r$ so the gap exceeds twice this cutting
error.

If two support points have magnitudes $a<b$, compare the constant
cubes. Flipping one bipartition class converts any negative constant
to its magnitude. For constant magnitude $b$ and signs $s_e$, the
free partition function for $T>0$ is
\begin{equation}\label{eq:even}
 2^{|B|}\cosh(b/T)^{|E(B)|}
 \sum_{\substack{A\subseteq E(B)\\ A\ {\rm even}}}
 t^{|A|}\prod_{e\in A}s_e,\qquad t=\tanh(b/T).
\end{equation}
Indeed an edge factor expands as
$\cosh(b/T)(1+t s_e B_e(\sigma))$ and summation over spins removes
sets having any vertex of odd degree. With all positive signs the
sum is nondecreasing in magnitude. Thus the gap is at least
$|E(B)|T\log(\cosh(b/T)/\cosh(a/T))$, tending to $|E(B)|(b-a)$
at zero.

Otherwise the support is $\{-b,b\}$ for some $b>0$. Choose
$m\ge c_d r^d$ vertex-disjoint unit squares in parallel coordinate
planes. Compare all positive signs with one negative edge on each
chosen square and all remaining edges positive. Group the even sets
in~\eqref{eq:even} into orbits under symmetric difference with the
chosen square boundaries. In an orbit the edges off these boundaries
are fixed, and each square contributes a representative subset of size
$j$ or its complement of size $4-j$, with opposite signs. The absolute
signed sum on an orbit divided by the corresponding positive sum
is therefore at most
\[
 \left(\max_{0\le j\le4}
   \frac{|t^j-t^{4-j}|}{t^j+t^{4-j}}\right)^m
 =\left(\frac{1-t^4}{1+t^4}\right)^m.
\]
Summing gives a gap of at least $mT\log((1+t^4)/(1-t^4))$,
tending to $2bm$ as $T\downarrow0$. Both limiting comparisons hold
for the maximum by the fixed-cube log-sum bound.

\paragraph{When zero belongs to the support.}
Choose another support point of magnitude $b>0$. Starting with all
internal bonds zero, insert this value on a single edge or on a simple
even cycle of length $n\ge4$ strictly inside $B$. All incident edges
off the chosen graph remain zero. Thus the response separates exactly
from the exterior regardless of penalties. Rectangles realize every
such $n$ in sufficiently large cubes. The single-edge change is
$f_T=T\log\cosh(b/T)$ for $T>0$ and $f_0=b$. By~\eqref{eq:even}
the cycle change minus $n$ times the single-edge change is
\[
 h_T(n)=T\log(1+\tanh(b/T)^n),\quad T>0,\qquad h_0(n)=0,
\]
since the product of signs around the cycle is positive. The numbers
$\tanh(b/T)$ at distinct positive temperatures are distinct in $(0,1)$.
In any vanishing linear combination of the $h_T(n)$ for all even $n$,
divide by the largest remaining base to the power $n$ and let
$n\to\infty$ along even integers. This forces its coefficient to vanish,
and iteration eliminates the positive temperatures. The single-edge
change then handles zero temperature. Hence the actual response vectors
span $\R^k$. A finite spanning subset fits in one fixed cube and the
maximum absolute projection on its vectors has strictly positive
minimum over the unit sphere.

\paragraph{Infinite support avoiding zero.}
Choose distinct support points on one half-line written $s x_j$,
$j\ge1$, with $s\in\{-1,1\}$ and $x_j>0$. Put $a=\inf_j x_j>0$.
The support is closed, so $sa$ belongs to it. Compare constant $sa$
on $B$ to changing one edge $e$ to $sx_j$. For $s=-1$ flip one
bipartition class inside $B$. Internal couplings then have positive
sign and crossing magnitudes and all exterior constraints are preserved.

Let $D$ be the internal edges of the smaller cube obtained by removing
the outermost vertex layer of $B$. If the finite list criterion fails,
for every $r\ge4$ there are an ambient box, boundary scores, a block
and a unit vector $u_r$ for which every projected gap with $e\in D$
and $j\le r$ has absolute value below $1/r$. Average these gaps over
a uniform $e\in D$ independent of exterior disorder. We will see that
the averaged responses cannot satisfy these inequalities.

At zero temperature choose a measurable baseline maximizer before
selecting $e$. Replacing the spins of $B$ by plus gains $2a$ per
disagreeing internal edge at a cost of at most twice the sum of
absolute crossing couplings. By maximality and exterior averaging,
the probability of disagreement at the chosen edge is $O(1/r)$.
With $y=x_j-a\ge0$, the maximum increases by exactly $y$ on agreement
and changes by at most $y$ in absolute value otherwise. The averaged
response tends to $y$ for each fixed $j$.

At $T>0$ let $m$ be the baseline Gibbs mean of $B_e$ at fixed exterior
disorder. Conditioning on every spin except one endpoint gives
$|m|\le\rho_T=\tanh(2da/T)<1$ because all bonds there equal $a$.
The change in the logarithm of the partition function gives the
averaged response
\[
 \int T\log\big(\cosh(y/T)+m\sinh(y/T)\big)\,d\nu_{r,T}(m)
\]
where $\nu_{r,T}$ averages over the random edge and exterior disorder.
By compactness pass to one subsequence along which $u_r\to u$ of
norm one and the finitely many laws converge weakly to $\nu_T$ on
$[-\rho_T,\rho_T]$. Denote the resulting integrals by $G_T(y)$ and
put $G_0(y)=y$. The integrands are continuous on these compact
intervals. For every $j$ the assumed inequalities thus imply
\[
 \sum_i u_i G_{T_i}(x_j-a)=0 .
\]

Each $G_T$ is real analytic on the real line. At any real argument
the quantity inside the logarithm is uniformly positive for
$|m|\le\rho_T$, so its local logarithm series in the relative change
converges uniformly on a sufficiently small complex disk. If the
sequence of arguments is bounded it has a finite accumulation point
and the identity theorem gives a zero combination on the whole line.
Otherwise there are already zeros tending to positive infinity.
Factoring out $(1+m)e^{y/T}/2$ gives, as $y\to\infty$,
\[
 G_T(y)=y+C_T+A_T e^{-2y/T}+O(e^{-4y/T}),\qquad
 A_T=T\int\frac{1-m}{1+m}\,d\nu_T(m)>0
\]
for $T>0$. The expansion is uniform in the integrand since $\rho_T<1$.
Along the unbounded zeros first the linear coefficient and then the
constant must vanish. Divide by the slowest remaining exponential.
Its positive factor $A_T$ forces the coefficient of the largest
remaining positive temperature to vanish. Iteration eliminates all
positive temperatures, and the linear coefficient then eliminates
zero temperature if present. This contradicts $|u|=1$ and proves the
finite list criterion.
\end{proof}

\section{The Gaussian approximation in free cubes}\label{sec:noise}

\begin{proof}[Proof of Theorem~\ref{th:noise}]
Write $m_e^i(J)$ for the finite-volume conditional bond mean at $T_i$,
using a uniform maximizer at zero. Distinct bond patterns tie only on
a finite union of hyperplanes of Gaussian measure zero. The gradient
of the score with respect to $J_e$ is therefore $m_e^i$ almost
everywhere also at zero temperature.

\paragraph{The input from the link overlap.}
For fields of correlation $r$ define
\[
 \overline Q_{ij}(J,\widetilde J)
 =V^{-1}\sum_{e\in E_L}m_e^i(J)m_e^j(\widetilde J).
\]
This is the conditional mean of the overlap of the bond products of
two independent samples given their respective disorders. By
\cite[Theorem~1]{annulus}, for $0\le r<1$ and $a=\log_2 d$ one has
\begin{equation}\label{eq:overlap}
 \norm{\overline Q_{ij}-q_{ij}(r)}_2
 \le C\exp\left\{-c\big[(1-|r|)^a\log L\big]^{1/(1+a)}\right\}.
\end{equation}
The estimate extends to $-1<r<0$. Indeed multiplying spins at $x$ by
$(-1)^{\sum_\ell x_\ell}$ and negating all bonds preserves scores and
negates bond products. On the full lattice this transformation commutes
with translations up to a global spin flip. Flip symmetry and uniqueness
in \cite[Theorem~1]{gauge} thus give the same oddness of the stationary
bond means under disorder reversal. The free score itself is even.

\paragraph{An integral of conditional overlaps.}
Represent $R_{ij}=v_i\cdot v_j$ with unit vectors and put
$J_e^i=v_i\cdot A_e$ for independent standard Gaussian vectors $A_e$.
Write $X=X_L$ and use $J^i(A)$ to specify its input. Each $X_i$ is a
Lipschitz function of $A$ with edge gradient $v_i m_e^i/\sqrt V$.
Let $A^t=tA+\sqrt{1-t^2}A'$ with $A'$ independent and let $\E'$ integrate
$A'$ alone. For a continuously differentiable $f$ with bounded gradient,
\begin{align}
 \E[X_i f(X)]&=\sum_j\E[\tau_{ij}\partial_j f(X)],\label{eq:stein}\\
 \tau_{ij}&=R_{ij}\int_0^1\E'\overline Q_{ij}
        \big(J^i(A^t),J^j(A)\big)\,dt .\nonumber
\end{align}
Indeed differentiate $\E[U(A^t)W(A)]$ in $t$. Gaussian integration by
parts in $A$ and $A'$ cancels the two second derivative terms of $U$
and leaves $\E[\nabla U(A^t)\cdot\nabla W(A)]$. Integrating from
independence to equality gives the covariance of $U(A),W(A)$.
The calculation for smooth functions extends to Lipschitz functions
of the underlying nondegenerate Gaussian variables by mollification,
with functions and gradients converging in Gaussian $L^2$. Use
$U=X_i$, $W=f(X)$ and the chain rule at points of differentiability
of $X$. This argument allows a singular law of $X$.

The paired fields in~\eqref{eq:stein} have correlation $tR_{ij}$.
By conditional contraction, Minkowski's inequality and~\eqref{eq:overlap},
\begin{align}
 \norm{\tau_{ij}-K_{ij}(R_{ij})}_2
 &\le C\int_0^{|R_{ij}|}
       \exp\left\{-c\big[(1-r)^a\log L\big]^{1/(1+a)}\right\}\,dr
 \le C'\Delta_L .\label{eq:tau}
\end{align}
The last step uses $1-r=\Delta_L y$. Even when $|R_{ij}|=1$ the
endpoint has zero integration measure. Taking $f(X)=X_j$ gives the
covariance estimate and proves positive semidefiniteness of $\Sigma$
by taking $L\to\infty$ for each fixed $R$.

For $Z\sim N(0,\Sigma)$ independent of $X$ set
$Y_s=\sqrt s X+\sqrt{1-s}Z$. For $0<s<1$, a $C^2$ function $h$
with bounded Hessian satisfies
\[
 \frac{d}{ds}\E h(Y_s)=
 \tfrac12\sum_{ij}\E[(\tau_{ij}-\Sigma_{ij})\partial_{ij}h(Y_s)] .
\]
This follows by~\eqref{eq:stein} conditional on $Z$ and Gaussian
integration by parts for $Z$, valid also for singular covariance.
Quadratic growth gives endpoint continuity. Integration
using~\eqref{eq:tau} proves the smooth-test estimate. Convolving a unit
Lipschitz test with Gaussian noise of scale $\varepsilon$ changes it
by $O_k(\varepsilon)$ and gives Hessian norm $O_k(1/\varepsilon)$
by differentiating the density once against its bounded gradient.
Take $\varepsilon=\sqrt{\Delta_L}$ and apply Wasserstein duality.
If $\Sigma$ is invertible, the sharper bound follows by moving one
derivative onto the density of $Z$ inside the last display. Conditional
on $A$, for smooth unit Lipschitz $h$ this costs at most
$\E|(\Sigma^{-1}Z)_i|/\sqrt{1-s}$ for the $ij$ entry. This is integrable
uniformly in the mollification scale.

\paragraph{Identifying all degeneracies.}
Expand $b_{e_\ell}^i$ in product orthonormal Hermites with coefficients
$c_{i\ell\alpha}$ indexed by finite multi-indices of the full lattice.
Correlated Hermites pair diagonally with factor $r^{|\alpha|}$ by the
Gaussian exponential generating function. Passing from finitely many
variables by $L^2$ approximation gives
\[
 q_{ij}(r)=\sum_{\ell,\alpha}c_{i\ell\alpha}c_{j\ell\alpha} r^{|\alpha|}.
\]
Cauchy--Schwarz gives absolute uniform convergence including endpoints,
hence continuity. Only odd degrees occur by staggering. Integrating
termwise, for $w\in\R^k$ we obtain
\begin{equation}\label{eq:tensor}
 w^\top\Sigma w=\sum_{\ell,\alpha}\frac1{n+1}
 \left\|\sum_i w_i c_{i\ell\alpha}v_i^{\otimes(n+1)}\right\|^2,
 \qquad n=|\alpha|\ \text{in each term}.
\end{equation}
For odd $n$ these tensors coincide on each unoriented line spanned by
some $v_i$. Across distinct lines they are independent for all large
odd $n$, because the Gram matrix of representatives has diagonal one
and off-diagonal entries tending to zero.

Suppose $w$ belongs to the null space. On any one line with index set
$I$ the coefficients in~\eqref{eq:tensor} must cancel at all high
degrees. Take multi-indices supported on the single edge $e=e_\ell$.
Then the bounded odd function
\[
 x\longmapsto\sum_{i\in I}w_i\,\E[b_e^i(J)\mid J_e=x]
\]
has only finitely many Hermite coefficients, so is a polynomial almost
everywhere. A polynomial bounded almost everywhere for a Gaussian
measure is constant, and oddness makes it zero.

We separate the temperatures in this identity by examining $x\to+\infty$.
Let $B$ be the sum of absolute couplings on the other edges incident
to one endpoint of $e$. Given $J$ and all spins except at that endpoint,
the conditional probability of bond product $-1$ at $T_i>0$ lies between
$(1+e^{2(x+B)/T_i})^{-1}$ and $e^{-2(x-B)/T_i}$. Since $B$ is independent
of $J_e$, has positive probability to be at most one and has all positive
exponential moments, the deficit
\[
 D_i(x)=1-\E[b_e^i(J)\mid J_e=x]
\]
lies between positive constant multiples of $e^{-2x/T_i}$ for a.e.\
$x\ge0$. At zero temperature a single spin flip rules out disagreement
if $x>B$, so $D_i(x)\le 2\Prob(B\ge x)$, decaying faster than every
fixed exponential.

Taking limits along a common full-measure set gives
$\sum_{i\in I}w_i=0$ and hence $\sum_{i\in I}w_iD_i(x)=0$. Group the
coefficients by temperature. After dividing by the slowest remaining
exponential, the two-sided deficit bounds force the coefficient sum
at the largest remaining positive temperature to vanish. Repeat and
then use the zero sum for the possible group at zero. Conversely
coordinates at identical temperatures on the same line agree by
evenness of the free score. This proves the null-space statement.
Deleting all repetitions gives an invertible covariance. Apply the
invertible estimate above and restore repetitions by a fixed linear
map to obtain the $W_1$ bound for fixed $R$.

\paragraph{Each scalar marginal.}
Let $\sigma^2=\Sigma_{ii}>0$, as follows from the rank result. For
smooth $0\le h\le1$ solve
\[
 \sigma^2 f'(x)-xf(x)=h(x)-\E h(Z_i).
\]
Multiplying by the centered normal density of variance $\sigma^2$ and
integrating from the nearer tail gives $|xf(x)|\le1$ by the Gaussian
tail bound, so $\norm{f'}_\infty\le2/\sigma^2$.
By~\eqref{eq:stein} the expectation discrepancy is at most
$2\norm{\tau_{ii}-\sigma^2}_1/\sigma^2$. Smooth tests in this range
suffice by regularity of finite Borel measures, giving the claimed
total variation estimate.
\end{proof}

\section{A rotation of the disorder}\label{sec:rotation}

\begin{proof}[Proof of Theorem~\ref{th:rotation}]
At every fixed angle the path derivative exists almost surely. Given
$J_\theta$, it is centered Gaussian of variance
$V^{-1}\sum_e m_e(J_\theta)^2\le d$ since
$-J\sin\theta+J'\cos\theta$ is an independent standard Gaussian field.
The centering is constant in $\theta$. Each finite path is absolutely
continuous by the score Lipschitz bound. Integrating the derivative,
using Jensen's inequality and Fubini's theorem, gives
\[
 \E|X_L(\theta)-X_L(\phi)|^p\le C_p|\theta-\phi|^p,\qquad p>1.
\]
This gives tightness, using tightness at zero. At any fixed angles the
disorders have correlation matrix $\cos(\theta_i-\theta_j)$, so
Theorem~\ref{th:noise} identifies the finite-dimensional limits and
hence the path limit.

Set $C(t)=K(\cos t)$. Continuity of $q$ gives
$C'(t)=-\sin t\,q(\cos t)=-q(1)t+o(|t|)$ at zero. For
$0<|k|\le|h|$ the covariance of the two difference quotients of $G$
at zero with steps $h,k$ equals
\[
 -\frac1{hk}\int_0^k\big(C'(h-t)-C'(-t)\big)\,dt .
\]
The error from replacing $C'(x)$ by $-q(1)x$ is $o(1)$, uniformly
for these steps, so the covariance tends to $q(1)$. The difference
quotients are Cauchy in $L^2$. Their limit $G'(0)$ has variance $q(1)$
and covariance $-C'(\theta)$ with $G(\theta)$.

At zero temperature set $Y=X_L'(0)=V^{-1/2}\sum_e m_e(J)J'_e$.
Here $m_e(J)^2=1$ almost surely, so the conditional variance given
$J$ is $d_L=|E_L|/V=d(1-1/L)$. Fix angles $\theta_j$ and real $t_j$,
and put
\[
 D=\exp\big(iuY+i\textstyle\sum_j t_j X_L(\theta_j)\big),
 \qquad \varphi_L(u)=\E D.
\]
Gaussian integration by parts in $J'$ with $J$ fixed yields
\[
 \partial_u\varphi_L(u)=-ud_L\varphi_L(u)
 -\sum_j t_j\sin\theta_j\,
    \E[D\,\overline Q(J,J_{\theta_j})].
\]
The first term differentiates the phase containing $Y$. In the second,
the derivative of the rotated score contributes the sine and its own
bond mean. Whenever $\sin\theta_j\ne0$, the correlation has modulus
strictly below one, and~\eqref{eq:overlap} makes the corresponding
expectation $q(\cos\theta_j)\varphi_L(u)+o(1)$ uniformly in $u$ since
$|D|=1$. The other terms vanish. Integrate the resulting linear
equation from zero on bounded $u$ intervals. The limit is the
characteristic function of $(G(\theta_j))_j$ at $(t_j)_j$ times
\[
 \exp\left\{-du^2/2-u\sum_j t_j\sin\theta_j\,q(\cos\theta_j)\right\}.
\]
This gives the joint law with $G'(0)+\sqrt{d-q(1)}N$ since
$-C'(\theta)=\sin\theta\,q(\cos\theta)$. Tightness of the path and
of the Gaussian slope gives the joint convergence.

Finally $d-q(1)=\sum_{\ell=1}^d\E[1-b_{e_\ell}(J)^2]$. Each term
is the mean conditional variance of a bond product. By stationarity
and countability the sum vanishes precisely when, for almost every
disorder, every bond product is conditionally deterministic. On the
connected lattice these products determine all spins up to simultaneous
reversal, which is exactly concentration of the conditional kernel
on a single pair.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}